\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath}
\usepackage[hidelinks,pdftitle={Dense reciprocal pairs of binary power series},
  pdfauthor={Vaed Prasad}]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\F}{\mathrm{F}_2}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\K}{\F(x)}
\title{Dense reciprocal pairs of binary power series}
\author{Vaed Prasad}
\date{November 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every $\varepsilon>0$ we construct an invertible series $A$ over
$\F$ such that, along a common sequence of prefixes, the proportion of
ones among the coefficients of $A$ and $A^{-1}$ exceeds $1-\varepsilon$.
This answers the formal power series question of Roland Bacher. Each
series in the construction has algebraic degree three over $\K$.
\end{abstract}

\section{The joint density}
For $S\in\F[[x]]$ and $N\ge1$, let $\wt_N(S)$ count the degrees
$0\le j<N$ at which $S$ has coefficient one. For a series $A$ with
constant coefficient one, write
\[
 D_N(A)=\frac{\wt_N(A)+\wt_N(A^{-1})}{2N},\qquad
 \delta(A)=\limsup_{N\to\infty}D_N(A).
\]
Bacher asked how large $\delta(A)$ can be~\cite{bacher}. His rational
example $A=(1+x)/(1+x+x^2)$ gives $5/6$. He asked separately whether
one can approach one among all power series and among rational functions.

\begin{theorem}
For every $\varepsilon>0$ there exists $A\in\F[[x]]$ with constant
coefficient one, of degree three over $\K$, such that
$\delta(A)>1-\varepsilon$.
\end{theorem}

The construction starts with a rational series $H$ whose coefficients
are eventually all one. We construct two sparse corrections to $H$ so
that the resulting series multiply to one. Their sparsity will be
measured on the same prefixes throughout.

\section{Constructing the reciprocal pair}
Fix $h\ge1$ and put $L=4^h$ and $P=1+x+x^{3L}$. Define
\[
 V=\prod_{j\ge0}P(x^{4^j}).
\]
Every factor has constant coefficient one, and the first nonconstant
term of the $j$th factor has degree $4^j$. Thus each coefficient of the
product stabilizes after finitely many factors. Taking a fourth power
over $\F$ replaces $x$ by $x^4$. Removing the first factor gives
$V=PV^4$, and cancellation of the unit $V$ gives $PV^3=1$.

\newpage
Put
\[
 H=\frac{P}{1+x}=1+\frac{x^{3L}}{1+x},\qquad T=x^{2L}V^2,\qquad
 A=H(1+T),\quad B=H(1+T+T^2).
\]
Both $A$ and $B$ have constant coefficient one. The product of the two
expressions in parentheses is $1+T^3$. Moreover,
\[
 H^2T^3=\frac{P^2x^{6L}V^6}{(1+x)^2}
       =\frac{x^{6L}}{(1+x)^2}=(H+1)^2.
\]
It follows that $AB=H^2+(H+1)^2=1$.

\section{Bounding the sparse corrections}
The two series that control the correction terms are $V$ and
$W=V/(1+x)$. Dividing $V=(1+x+x^{3L})V^4$ by $1+x$ gives
\begin{equation}\label{eq:W}
 W=V^4+x^{3L}(1+x+x^2+x^3)W^4,
\end{equation}
since $V^4/(1+x)=(1+x)^3W^4$. Write $v(n)=\wt_n(V)$ and
$w(n)=\wt_n(W)$. For any series $S$, the nonzero coefficients of $S^4$
below degree $4n$ are exactly those of $S$ below $n$, moved to four
times their original degrees. Multiplication by a nonnegative power of
$x$ can only decrease a prefix count, and the count for a sum is at most
the sum of the counts. Applying these facts to $V=PV^4$ and
\eqref{eq:W} yields
\[
 v(4n)\le3v(n),\qquad w(4n)\le v(n)+4w(n).
\]
If $4n\le L$, the summand $x^{3L}V^4$ contributes nothing below $4n$,
so $v(4n)\le2v(n)$. From $v(1)=1$ we obtain $v(L)\le2^h$. Also $W$
agrees with $V^4$ below $L$, giving $w(L)=v(L/4)\le2^h$. Adding the
two general inequalities and iterating now gives, for every $k\ge0$,
\begin{equation}\label{eq:weight}
 v(4^k L)+w(4^k L)\le 4^k\bigl(v(L)+w(L)\bigr)\le 4^k\,2^{h+1}.
\end{equation}

The deviations from $H$ have particularly simple expressions. Expanding
$A+H=HT$ and $B+A=HT^2$ gives
\begin{equation}\label{eq:changes}
 A+H=x^{2L}\bigl(V^2+x^{3L}(1+x)W^2\bigr),\qquad B+A=x^{4L}W.
\end{equation}
For the first identity use $V^2/(1+x)=(1+x)W^2$. For the second use
$PV^4=V$. Below degree $N$, squaring a series can only decrease its
prefix count. Hence at most $v(N)+2w(N)$ coefficients change from $H$
to $A$, and at most $w(N)$ more change from $A$ to $B$.

Since $1/(1+x)=\sum_{j\ge0}x^j$, every coefficient of $H$ from degree
$3L$ onward is one. In the two prefixes of $A$ and $B$ together, the
total number of zeros is at most
\[
 6L+\bigl(v(N)+2w(N)\bigr)+\bigl(v(N)+3w(N)\bigr)
 \le 6L+5\bigl(v(N)+w(N)\bigr).
\]
\newpage
Set $N_k=4^k L$. Divide by $2N_k$ and apply \eqref{eq:weight} to obtain
\[
 1-D_{N_k}(A)\le \frac{3}{4^k}+\frac{5}{2^h}.
\]
Here $A$ depends only on $h$. With $h$ fixed, $N_k\to\infty$, so
$\delta(A)\ge\limsup_{k\to\infty}D_{N_k}(A)\ge1-5/2^h$. Choosing $h$
with $5/2^h<\varepsilon$ proves the density assertion.

\paragraph{Lower densities.}
For $N_k\le N<N_{k+1}$, the number of zeros in the two prefixes of
length $N$ is bounded by their number at $N_{k+1}$. Since $N_{k+1}=4N_k$,
\[
 1-D_N(A)\le4\bigl(1-D_{N_{k+1}}(A)\bigr)\le 3/4^k+20/2^h.
\]
Thus the joint lower density is at least $1-20/2^h$. The zero count in
either series is bounded by the combined count, so each individual lower
density is at least $1-40/2^h$.

\section{Algebraic degree}
Put $K=\K$. Since $3L$ is even, $P'=1$. Every irreducible factor of
the nonconstant polynomial $P$ occurs with multiplicity one. Thus
$1/P$ has a pole of order one at such a factor, whereas every pole of
a cube in $K$ has order divisible by three. The cubic $Y^3-1/P$ has
no root in $K$ and is irreducible. As $V^3=1/P$, we have $[K(V):K]=3$.
The formula for $A$ gives $A\in K(V)$. Conversely,
$V^2=(A/H+1)/x^{2L}$ and $V=P(V^2)^2$, so $V\in K(A)$. This gives
$[K(A):K]=3$ and completes the proof. Bacher's question for rational
functions remains outside the reach of this construction.

\paragraph{Related work.}
Cooper, Eichhorn and O'Bryant~\cite{ceo} studied densities of reciprocals
of binary series, including random series and series with finite support.
Anders~\cite{anders} exhibited four families of four-term polynomials
whose reciprocals have densities tending to one. Each input polynomial
has finite support and hence density zero. The theorem here controls the
two members of each reciprocal pair on common prefixes.

\paragraph{Formalization and contributions.}
Vaed Prasad directed this work. OpenAI Codex agents developed the mathematical
construction and proof, wrote the Lean formalization, and drafted this
manuscript. The \href{https://github.com/lefttosolve2/open-math-agents/pull/147462}{Lean proof (Left to Solve \#147462)}
verifies the limsup assertion against the
\href{https://github.com/lefttosolve2/open-math-agents/pull/97434}{statement contributed by \texttt{mradon1337}}.
The manuscript and proof are collected in the
\href{https://github.com/vaedprasad/mo-121196-palomar}{accompanying repository}.

\end{document}